\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,tabularx,microtype,fancyhdr,xcolor,tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{122F41}
\definecolor{sea}{HTML}{006B63}
\definecolor{rust}{HTML}{A1421B}
\definecolor{slate}{HTML}{465D6C}
\definecolor{line}{HTML}{BBCFD0}
\definecolor{wash}{HTML}{E2F1EC}
\usepackage[unicode,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksopen=true,
 bookmarksopenlevel=2,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\runningtitle}{Tensor Geometry of Measurement}
\bookmarksetup{open,openlevel=1,numbered}
\renewcommand{\headrulewidth}{.35pt}
\fancypagestyle{opening}{\fancyhead{}\fancyfoot[L]{}\renewcommand{\headrulewidth}{0pt}}
\newcommand{\partpage}[2]{\ifnum\value{section}>0\clearpage\fi\section[#1]{\color{ink}#2}}
\newcommand{\room}[1]{\par\begingroup
 \vskip0pt plus #1\penalty-100\vskip0pt plus -#1%
 \vskip#1\penalty9999\vskip-#1\vskip0pt\endgroup}
\newcommand{\topic}[2]{\room{9\baselineskip}\subsection[#1]{\color{ink}#2}}
\newcommand{\stephead}[1]{\room{5\baselineskip}\par\smallskip
 {\bfseries\color{ink}#1\par}\nobreak}

\newcommand{\lead}[1]{\par\smallskip{\color{sea}\bfseries #1}\enspace}
\newcommand{\captionline}[2]{\par\nobreak{\small\color{slate}\textbf{\color{ink}#1.} #2\par}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newcommand{\proofdone}{\unskip\nobreak\hfill$\square$\par}
\newcounter{claim}
\newcommand{\result}[3]{\room{8\baselineskip}\par\smallskip
 \refstepcounter{claim}\label{#1}%
 \ifnum\value{subsection}>0
  \bookmark[level=3,dest=\HyperDestNameFilter{claim.\arabic{claim}}]{#2 \theclaim. #3}%
 \else
  \bookmark[level=2,dest=\HyperDestNameFilter{claim.\arabic{claim}}]{#2 \theclaim. #3}%
 \fi
 {\bfseries\color{sea}#2 \theclaim.\enspace\color{ink}#3\par}\nobreak}

\makeatletter
\newcommand{\pricebookmark}[1]{\bookmark[level=2,dest=\@currentHref]{#1}}
\makeatother

\hypersetup{pdfauthor={Zhongpai Gao},
pdftitle={Tensor Geometry of Measurement: Identifiability and the Cost of Sharing},
pdfsubject={Sharp ambiguity of optimal linear prediction under incomplete observations}}
\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{sea}T7\quad / \quad MEASUREMENT}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{sea}7 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\pdfbookmark[0]{Tensor Geometry of Measurement}{cover}
{\fontsize{22}{26}\selectfont\bfseries\color{ink}Tensor Geometry of Measurement:\par}
{\fontsize{18}{23}\selectfont\bfseries\color{ink}Identifiability and the Cost of Sharing\par}
\medskip
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\textbf{Abstract.}
A benchmark reports how well small groups of features predict each
task. Can we infer the penalty for forcing all tasks to use one
feature selection? We study unit targets and real least squares
with known features. For each choice we observe the first $h$
moments of the feature operator at the target. When its positive
spectrum lies in $[1-c,1+c]$, $0<c<1$, the sharp ambiguity in
optimal worst-task loss is $D=2/(1+T_h(1/c))$, where $T_h$ is the
Chebyshev polynomial. With at least two tasks the sharp ambiguity
in the cost of sharing is larger, $2D-D^2$. Two paths attain it.
We prove that all refits on at most $h$ columns are equivalent to
the individual interaction entries through order $h$.
For a fixed dictionary and individual interaction measurements we
give an exact formula for the ambiguity of any quadratic score.
The formula combines separation in a graph with a scalar shift
that enforces equal target norms. For $T$ full gradient steps without a spectral gap,
we realize arbitrary matched spectral pairs on one design.
Sharp uncertainty in the sharing cost is a vertical chord length.
Fixed small tolerance requires order $\Theta(\sqrt T)$ in the worst case.

\section[The question]{What can a benchmark tell us?}
A frozen video encoder offers several sets of features. A coach wants two linear
predictors, one for a ball's horizontal velocity and one for its vertical velocity.
Normalize each target vector to length one and score the worse of the two squared errors.
\par How much does the score increase when both predictors must use the same feature set?
The benchmark releases each predictor's error after fitting every single feature and
every pair, but keeps the velocity labels private. Can we work out the cost of sharing
from those scores?
\lead{A numerical example.}
Take two tasks and record all fits with one or two features. In the
example on page~\pageref{sec:interlower} the same features give
the same recorded errors for two lists of targets. Yet the optimal
worst losses are
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Targets & Shared $E^*$ & Private $I^*$ & Difference $\Gamma$\\
\midrule
First list & $1/4$ & $1/4$ & $0$\\
Second list & $7/16$ & $0$ & $7/16$\\
\bottomrule
\end{tabular}
\end{center}
The best common choice gets worse while the private choices get
better. The two changes add. Our first result determines how far
apart these answers can be.

\clearpage
\topic{Model}{What stays fixed when the targets change?}
For each of $s$ tasks let $q_i$ be a real unit vector. An action
$a$ in a common nonempty menu specifies a known feature matrix
$A_i(a)$ in that task's space. Write $P_{ia}$ for the orthogonal
projection onto its columns. Each task can use all real coefficient
vectors. Its loss is $R_i(a)=1-q_i^\top P_{ia}q_i$. For $\rho$
equal to the maximum or a weighted mean with nonnegative weights
summing to one, define
\[
 E^*=\inf_a\rho((R_i(a))_i),\quad
 I^*=\rho((\inf_a R_i(a))_i),\quad
 \Gamma=E^*-I^*.
\]
Private decisions use the same menu, once per task. Every
comparison fixes the menu and matrices and varies the unit targets.
The same target list must account for both optima.

\lead{Three levels of observation.}
Write $L=AA^\top$ and suppress the task index. At the first level
we see only $q^\top L^k q$ for $1\le k\le h$ at each action.
At the second we see every term of each expansion and may also
mix columns from different actions. At the third we see $z=A^\top q$,
so the gain is exactly $z^\top(A^\top A)^\dagger z$. Here
$\dagger$ denotes the Moore--Penrose inverse. With all pooled refits on at most $h$ columns
we can recover the second level exactly, even with dependent columns.
If only within-action refits are available, we recover each action's
moments but may miss cross-action signs.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
Fixed data & Result & Page\\
\midrule
Spectral interval & \hyperref[sec:interactionwidth]{Theorem 1. Sharp uncertainty for two optima} & \pageref{sec:interactionwidth}\\
All small refits & \hyperref[sec:refit]{Proposition 3. Recovering local products} & \pageref{sec:refit}\\
One entry record & \hyperref[sec:signrecords]{Theorem 4. All feasible signs} & \pageref{sec:signrecords}\\
One dictionary & \hyperref[sec:rankdiameter]{Theorem 5. Diameter of a given score} & \pageref{sec:rankdiameter}\\
Policy laws & \hyperref[sec:learnambiguity]{Corollaries 6 and 7. Entries versus sums} & \pageref{sec:learnambiguity}\\
\bottomrule
\end{tabularx}
\end{center}

\lead{Relation to earlier work.}
Moment matching \cite{wu} bounds one action, as in TG \cite{tg}.
Here the same signs must move the shared and private optima in
opposite directions. For a fixed dictionary we use a bilinear
reduction from phase retrieval \cite{quadraticretrieval}.
T2 compares targets with identical tensor marginals. Here the
observations are small fits. Section 4 fixes the probabilities
of the available rules. Section~\ref{sec:steps} fixes the training time.
\lead{Reading the formulas.}
A diameter is a worst difference between two answers consistent
with the same data. Zero diameter means the data determine the
answer. For one real quantity, an interval with exact endpoints
also gives an optimal estimate under absolute error: the midpoint
has worst error half the diameter. No estimator can do better
because either endpoint could be the truth.

\clearpage
\section[Moment bounds]{How much can the cost of sharing still vary?}\label{sec:interactionwidth}
For each task and action write $A=A_i(a)$ and $L=L_i(a)=AA^\top$.
We observe only
\[
 m_{ik}(a)=q_i^\top L_i(a)^k q_i,\quad 1\le k\le h .
\]
We call $h$ the measurement order. It counts products of feature
operators, independently of the number of tensor legs. If $A$
has columns $u_j$, each moment sums the order-$k$ interaction array
\[
 \mathcal T_{j_1\ldots j_k}
 =\ip q{u_{j_1}}\ip{u_{j_1}}{u_{j_2}}\cdots
   \ip{u_{j_{k-1}}}{u_{j_k}}\ip{u_{j_k}}q .
\]
For $k=1$ this is the squared inner product. The sign of a long
chain can matter even if all shorter chains agree.

\lead{Theorem 1. Sharp uncertainty in the cost of sharing.}
Take $s\ge2$, $h\ge1$ and $0<c<1$. After a known positive
rescaling for each task and action, let every positive eigenvalue
of $L_i(a)$ lie in $[1-c,1+c]$. Set
\[
 C=T_h(1/c),\qquad D=2/(C+1),\qquad
 T_h(\cos u)=\cos(hu).
\]
In each comparison fix the menu, matrices and rescalings. Vary
only the unit targets, requiring identical moments for every task
and action. The table gives the largest absolute differences over
all such comparisons, including all dimensions and menus. Each column
is optimized separately. The private benchmark takes the same
aggregate of the individually optimized losses.
\[
\begin{array}{lcc}
\toprule
\text{Aggregate}& E^* & \Gamma\\
\midrule
\text{Worst task} &D&2D-D^2\\
\text{Mean with simplex weights } w &D&
 \min\{2D-D^2,\,1-\max_i w_i\}\\
\bottomrule
\end{array}
\]
The loss bound also holds for one task, where $\Gamma=0$.
\lead{Information in the attaining examples.} The examples use finite menus with fixed known features. They
still agree if one observes each interaction entry through order
$h$, including mixed choices of actions, and the loss after fitting
any $h$ or fewer individual columns. By Proposition 3 these pooled refits suffice to recover all entries. The signed linear observations
$A_i^\top q_i$ are not part of this experiment.

\lead{Interpretation.} The design is identical across
the two instances. The difference lies in the position of the
targets relative to the features. For example, $h=2$, $c=1/2$
give $C=7$, $D=1/4$ and worst-task uncertainty $7/16$ in $\Gamma$.

The one-action bound and path construction also appear
in the applications supplement of \cite{tg}. We include their proofs
because the sharp sharing construction needs both endpoint values.
For moments and Krylov spaces see \cite{golubquad}. Linial and
Nisan \cite{linial} bound union sizes from small intersections.
Tridiagonal examples also occur in optimization lower bounds
\cite[Theorem~3.14]{bubeck}. Here two paths must hide opposite
changes in the shared and private optima in a single design.

\clearpage
\phantomsection\label{sec:interupper}
\pdfbookmark[2]{Proof of Theorem 1. Comparing two unknown optima}{interupper}
\stephead{Proof of Theorem 1. From short measurements to two optima}

Drop the task and action indices. At zero the polynomial
$p(x)=1-T_h((1-x)/c)/C$ vanishes. Elsewhere on the spectrum
it lies between $1-1/C$ and $1+1/C$. The gain $1-R$ is the
target energy in the positive eigenspace of $L$. Evaluating
$Q=q^\top p(L)q$ uses just the recorded moments. Consequently
\[
 l=\max\{0,1-Q/(1-1/C)\}\le R\le
 u=1-Q/(1+1/C)\le D+(1-D)l .
\]
The last inequality is equality before clipping the lower endpoint.
If $Q$ is available only in an interval, use its upper endpoint
for $l$ and lower endpoint for $u$, clipping both to $[0,1]$.
The sharp widths below are for exact observations.

\lead{The same comparison in gains.}
Two compatible gains $g=1-R$ and $g'=1-R'$ satisfy
$(1-1/C)g\le Q\le(1+1/C)g'$ and the reverse comparison. Since
$(C-1)/(C+1)=1-D$, this gives
\begin{equation}\label{eq:gainratio}
 (1-D)g\le g',\qquad (1-D)g'\le g .
\end{equation}
Corollary 7 uses this form because training averages gains with
nonnegative weights.

\lead{Optimize the endpoints separately.}
Write $E_l,E_u$ for the two joint optima using these arrays and
$I_l,I_u$ for the corresponding private baselines. Both aggregates
are monotone and commute with a common positive affine change, so
\[
 E_u\le D+(1-D)E_l,\qquad I_u\le D+(1-D)I_l .
\]
Every compatible answer satisfies
\[
 E_l\le E^*\le E_u,\qquad
 (E_l-I_u)_+\le\Gamma\le E_u-I_l .
\]
Indeed $E_l\ge I_l$ and $E_u\ge I_u$, since each private
optimum uses its own action. The first width is at most $D$. For the second, the width is
at most $E_u$ and also at most $(E_u-E_l)+(I_u-I_l)$. If
$E_l\le D$ the first bound is at most $D+(1-D)D$. Otherwise
the second is at most $D(1-E_l)+D$. Both give $2D-D^2$.
For a weighted mean, choosing actions approaching the private
optimum of a heaviest task shows $\Gamma_w\le1-\max_iw_i$.
Intersect the interval with this bound.

\lead{How many contractions suffice?}
For a positive spectrum in $[\lambda,\Lambda]$ with
$0<\lambda<\Lambda$, rescale by $2/(\lambda+\Lambda)$.
Writing $\kappa=\Lambda/\lambda$ and
$z=(\sqrt\kappa-1)/(\sqrt\kappa+1)$ gives
\[
 C=(z^{-h}+z^h)/2,\qquad D=4z^h/(1+z^h)^2 .
\]
This follows by the cosine recurrence. Thus $8z^h\le\epsilon$
suffices for both widths. At $\kappa=1$ the first moment suffices.
No fixed order gives a uniform small width when the smallest
positive eigenvalue can approach zero, as the construction shows.

\clearpage
\phantomsection\label{sec:interlower}
\pdfbookmark[2]{Proof of Theorem 1. Two paths with the same observations}{interlower}
\stephead{Proof of Theorem 1. Two paths with the same observations}

We first hide one sign at opposite ends of a path. We then build
two copies. One favors the common choice when the sign is positive.
The other favors each private choice when it is negative.

Use a path on vertices $0,\ldots,h$ with normalized adjacency
$J_{ij}=1/\sqrt{d_i d_j}$ on edges, zero otherwise, where $d_i$
is the degree. Let $G=I-cJ$. The vectors
$(\sqrt{d_i}\cos(\pi mi/h))_i$, $0\le m\le h$, have eigenvalues
$\cos(\pi m/h)$ for $J$ by cosine addition. Hence $G$ is positive
definite and $T_h(J)$ reverses coordinates. The endpoint submatrix
of $G^{-1}$ has equal diagonal $a$ and off-diagonal $b>0$ by
symmetry and the geometric series. In fact $a=Cb$: the polynomial
$(C-T_h(x))/(1-cx)$ has degree $h-1$, so its value at $J$ has
zero corner entry.

Put $t=(a+b)^{-1/2}$, $E=[e_0,e_h]$. The matrix
$G-t^2EE^\top$ is positive semidefinite since
$\norm{G^{-1/2}E}_{\rm op}^2=a+b$. Realize this residual Gram
matrix in a fresh interior space. To the first and last columns
add respectively $t f$ and $t g$ for two orthogonal unit endpoint
directions. The columns now have Gram matrix $G$. The projection
of $(f\pm g)/\sqrt2$ onto their span has squared norm
$t^2(a\pm b)$, respectively $1$ and $1-D$. One such action for
each task already attains diameter $D$ for $E^*$.

\lead{One joint action and $s$ alternatives.}
In a separate space for each task use hidden targets
$q_\pm=(f\pm g)/\sqrt2$. For the common action use the path
above with endpoints tilted to
$\sqrt{1-D}f+\sqrt D f'$ and $\sqrt{1-D}g+\sqrt D g'$,
where $f',g'$ are fresh orthonormal directions. For alternative
$i$ give only task $i$ a second path with endpoints $f,-g$,
using a disjoint interior. Other tasks predict zero. Their $L=0$ has no positive eigenvalues,
so the spectral condition holds.
For the tilted path the squared projection gains are multiplied by $1-D$. Reversing the last endpoint exchanges the two untilted gains. The resulting losses are
\[
\begin{array}{lccc}
 &\text{common}&\text{own alternative}&\text{other alternatives}\\
 q_+&D&D&1\\
 q_-&2D-D^2&0&1
\end{array}
\]
For $q_+$ the common action attains every private optimum $D$.
For $q_-$ each private optimum is zero. Under worst loss, every
alternative fails on another task, so the common action wins at
$2D-D^2$. Under a weighted mean the best alternative costs
$1-\max_i w_i$. The smaller of this number and $2D-D^2$ is both
the shared loss and the sharing cost. This includes zero weights.

\begin{center}
\begin{tikzpicture}[x=1.65cm,y=.84cm,font=\small]
\foreach \y/\name/\col in {1/Common/sea,0/Alternative/rust}{
 \node[left,ink] at (-.24,\y) {\name};
 \draw[\col,very thick] (0,\y)--(2,\y);
 \foreach \x in {0,1,2}{
  \fill[\col] (\x,\y) circle (2.15pt);
  \node[above,slate] at (\x,\y) {\scriptsize $\x$};}}
\foreach \x in {0,2}{\draw[slate,dashed] (\x,0)--(\x,1);}
\node[right,ink] at (2.36,.85) {The right endpoint flips.};
\node[right,ink] at (2.36,.20) {Two columns cannot see it.};
\end{tikzpicture}
\end{center}
\captionline{Order two}{Dots are features. Lines join nonorthogonal
features. A word that sees both ends needs at least three dots.}

Only the ends see the target. Cross-path inner products can
connect only two left ends or two right ends. Within a path
one step changes the index by at most one. A word of at most
$h$ columns cannot connect opposite ends. Its value is unchanged
by the sign flip. Any subset of at most $h$ columns likewise has
orthogonal connected components, each meeting endpoints on at most
one side. A component can contain both right ends. They flip together,
so each component's observations change by at most a global sign.
This preserves even a rank-deficient refit. This also
proves indistinguishability for the one-action example.\proofdone

\clearpage
\topic{Product features}{When do local angles make the error small?}\label{sec:localangles}
The uniform bound in Theorem 1 is useful when the features themselves
control $c$. The following sufficient test uses small matrices
on individual legs. It also allows arbitrary overlap inside each
block, after removing its redundant columns.

\lead{Proposition 2 (product features and local contractions).}
Suppose a predictor fits a sum of $H$ tensor product subspaces with
orthonormal local frames $V_{aj}$ on legs $j=1,\ldots,k$.
Write $U_a=\bigotimes_j V_{aj}$, $A=[U_1\ \cdots\ U_H]$ and
$P_a=U_aU_a^\top$. For $a\ne l$ put
\[
 B_{al}=\prod_j\norm{V_{aj}^\top V_{lj}}_{\rm op},
 \qquad B_{aa}=0 .
\]
If $\|B\|_{\rm op}\le c<1$, the positive spectrum of
$L=AA^\top$ lies in $[1-c,1+c]$. This includes the case where
some legs are entirely shared. In particular if every block pair
has at least $r$ legs with largest principal cosine at most $\beta$,
one may use $c=(H-1)\beta^r$ whenever this is below one.

\lead{Proof.}
In the block Gram matrix, off-diagonal operator norms are the
entries of $B$ by the tensor product identity for singular values.
For a block vector $v$ let $z_a=\norm{v_a}$. Then
\[
 |v^\top(A^\top A-I)v|\le z^\top Bz\le c\norm v^2 .
\]
The nonzero spectra of the two Gram operators agree.
The row sum estimate proves the last assertion. This refines a
block coherence test \cite{blockcoh} by retaining all the pair
bounds. For nonproduct blocks one may still use the actual
cross-block operator norms.\proofdone

\lead{Computing higher orders.}
For a product target $q=\bigotimes_j q_j$ the contribution of
a word of blocks $(a_1,\ldots,a_m)$ to $q^\top L^m q$ is
\[
 \prod_j q_j^\top
  (V_{a_1j}V_{a_1j}^\top)\cdots
  (V_{a_mj}V_{a_mj}^\top)q_j .
\]
Expand a sum of product targets bilinearly, including cross terms.
Alternatively iterate $v\mapsto\sum_a P_av$ starting from $q$.
For general networks the same scalar is a contraction of copies
of the feature tensors with their transposes. Neither procedure
guarantees cheap intermediate tensors. If $\|B\|_{\rm op}\ge1$
the test is inconclusive. A direct positive-spectrum bound or
\hyperref[sec:outputbudget]{Appendix A} still applies for algebraic data.

\clearpage
\section[From fits to interactions]{What can we recover from refitting small sets?}\label{sec:refit}
Fix one task. Collect nonzero columns in a known matrix $U$.
Duplicates are allowed. Let $G=U^\top U$ and $z=U^\top q$.
The unknown target $q$ has unit norm. Join distinct indices $i,j$
when $G_{ij}\ne0$. Write $d(i,j)$ for graph distance and use
infinite distance between disconnected vertices.

\lead{Proposition 3 (equivalent records).}
For an integer $h\ge1$, any one of the following exact records
determines the other two:
\begin{enumerate}
\item the squared least-squares residual $r_J$ on every subset $J$
of at most $h$ columns of $U$,
\item all individual interaction entries through order $h$,
\item the products $z_i z_j$ for all pairs with $d(i,j)<h$,
including $i=j$.
\end{enumerate}
In particular the first record determines the summed moments.
To recover interactions across different actions one must allow
refits on the pooled dictionary. Refitting separately within each
action suffices for its own moments.

\lead{Proof.}
Divide the interaction along a shortest path by its nonzero edge
product to get $z_i z_j$. Conversely a nonzero word has endpoints at
distance less than $h$, so their product determines the entry.
For a subset $J$ of size at most $h$, its induced components are
orthogonal. Within a component every pair has distance below $h$.
Thus all terms in $1-r_J=z_J^\top G_{JJ}^\dagger z_J$ are known,
since the pseudoinverse is block diagonal.

It remains to recover the products from the refits. Singleton
fits give $z_i^2=G_{ii}(1-r_{\{i\}})$. Induct on distance. On a
shortest path of length $m<h$ write $J=(j_0,\ldots,j_m)$ in path
order and $B=G_{JJ}$. There is no chord, so $B$ is tridiagonal.
The bordered determinant identity gives
\[
 z_J^\top\operatorname{adj}(B)z_J=(1-r_J)\det B .
\]
For invertible $B$ this is the projection formula. If $B$ is
singular the columns are dependent even after adjoining $q$,
so both the bordered determinant and $\det B$ vanish. The identity
still holds. All terms on the left except the endpoint product
are known by induction. Its coefficient is
$2(-1)^m\prod_{t=1}^m G_{j_{t-1}j_t}\ne0$ by triangular cofactor
expansion. Division recovers the missing product.\proofdone

\lead{The common path argument.}
T6, Theorem 4, uses the same path with several outputs and
invertible Gram matrix. Here even duplicate columns are allowed.
A small coefficient amplifies noise. Compare sign recovery from
principal minors \cite{cycles}.
Here the feature Gram matrix is already known. Only correlations
with one additional vector are missing.

\clearpage
\topic{Feasible targets}{Which missing signs can still matter?}\label{sec:signrecords}
Proposition 3 recovers local products. What can we infer about all the signs at once?
In a given network, repeated features can enforce enough equations
to settle the question exactly. We give a finite calculation for
real linear predictors. It uses individual interactions, potentially
including probes across actions. The summed moments alone do not
give this record.

\lead{Experiment.}
For one task collect all available nonzero columns, including any
probe columns, in a known matrix $U$ with $n$ columns in $\R^d$.
An action allows a specified subset. Its gain is $q^\top P_a q$,
where $P_a$ projects onto their span and $q$ is an unknown unit
vector. The full Gram matrix $G=U^\top U$ may be singular.
Observe the individual entries of the interaction arrays of Theorem 1
through order $h\ge1$. All statements here concern exact data.

\lead{Theorem 4 (complete list from one record).}
Join columns $i,j$ when $G_{ij}\ne0$. Compute distances in this
graph \emph{before} removing vertices. Keep the active vertices,
those with $|u_i^\top q|>0$, and link two of them when their original
distance is less than $h$. Suppose this gives $k$ connected components.
Within each component recover the signed observations relative
to one chosen sign. Put these vectors, extended by zero, into
the columns of $Z\in\R^{n\times k}$. If the columns of $N$ span
$\ker U$, form $B=N^\top Z$. With $G^\dagger$ the pseudoinverse,
the complete list of possible correlation vectors is
\[
 \boxed{\quad z=Zs,\quad s\in\{-1,1\}^k,\quad Bs=0,\quad
         z^\top G^\dagger z\le1.\quad}
\]
Require equality when $\operatorname{rank}U=d$. For a consistent
record with $k>0$, at most $2^{k-\operatorname{rank}B-1}$
candidates need checking up to global sign. For $k=0$ test $z=0$.

\lead{Proof.}
First-order measurements give magnitudes. In particular, for
$h=1$ the active vertices are all singletons. For a shortest path with
at most $h$ vertices divide the observed entry by the product of
the nonzero edge inner products to recover the endpoint product.
Propagate signs on each component. Consistency is assumed, or can
be checked by substitution. Conversely every nonzero word joins
active endpoints in the same component, so independent component
flips preserve the entire record. The kernel equations are exactly
$z\in\operatorname{ran}U^\top$. The minimum norm solution is
$UG^\dagger z$ with squared norm $z^\top G^\dagger z$. Complete
it to a unit vector in $\ker U^\top$ if needed and possible.
Elimination in $Bs=0$ leaves $k-\operatorname{rank}B$ free signs.
Fix one to remove the global reversal. Reject a choice if a pivot
coordinate is not a sign or the norm test fails.\proofdone

\clearpage
\topic{Local rank loss}{An exact test before seeing a target}\label{sec:rankdiameter}
How large can the remaining ambiguity be for a particular
quadratic score $q^\top M q$, with $M$ real symmetric? A fixed
predictor uses $M=P_a$. A comparison uses a difference of projectors.
Here the record may vary, but both targets must give the same
record for this fixed $U$.

For a column set $I$, put $X_I=\ker U_{I^c}^\top$. These are the
vectors whose observations vanish outside $I$. Write $\Pi_I$ for
the orthogonal projector onto $X_I$. Let $J_h(I)$ contain all
vertices at graph distance at least $h$ from $I$, including
disconnected vertices. Distance from the empty set is infinite.
Then
\[
 \dim X_I=\dim\ker U^\top+
 \underbrace{\operatorname{rank}U-\operatorname{rank}U_{I^c}}_
 {\text{rank lost by deleting }I}.
\]

\lead{From tensor legs to the test.}
For product columns $u_j=\bigotimes_\ell u_{j\ell}$, compute
$G_{ij}=\prod_\ell\ip{u_{i\ell}}{u_{j\ell}}$.
Every column rank used here is the rank of a principal Gram matrix.
One can work in the span of the columns and its orthogonal complement.
Thus the test needs only Gram data, the ambient dimension and the score in these coordinates.

\lead{Theorem 5 (diameter of a quadratic score).}
Over all records for this $U$, the largest absolute score difference
between unit targets agreeing on individual entries through order $h$ is
\[
 \boxed{\quad \mathcal D_h(M)=2\max_{I\subseteq[n]}
       \min_{\lambda\in\R}
       \|\Pi_I(M-\lambda I_d)\Pi_{J_h(I)}\|_{\rm op} .\quad}
\]
For $M$ supported on the span of $U$, a term vanishes if either
deletion loses no rank. The score is determined for every record
exactly when each compressed $M$ is a scalar multiple of the
corresponding compressed identity. The ambient dimension enters
through the two kernels. The formula tests up to $2^n$ subsets.
This count is an upper bound on the search, with no claim of
necessity. For algebraic data the scalar minimum is computable exactly:
requiring the norm of a compressed difference $R$ to be at most
$t\ge0$ amounts to $t^2 I-R^\top R\succeq0$. Use its principal
minors and real quantifier elimination as in Proposition A.1.

\lead{Proof.}
Use the sum and difference variables of the bilinear test for
generalized phase retrieval \cite[Theorem~2.1]{quadraticretrieval}.
For indistinguishable $q,q'$ write $x=(q+q')/2$, $y=(q-q')/2$.
Then $x\perp y$ and $\norm x^2+\norm y^2=1$. First-order agreement
gives disjoint supports of $U^\top x,U^\top y$. Agreement on paths
makes the supports at least $h$ apart: a shorter path would detect
opposite endpoint signs. Conversely these support conditions give
agreement on all words. Taking $I$ to be the support of $U^\top x$
gives $x\in X_I$, $y\in X_{J_h(I)}$. In turn, every such pair of subspace vectors with $x\perp y$
and $\norm x^2+\norm y^2=1$ gives unit targets $x+y,x-y$ with
identical observations. The score difference is $4x^\top My$.
Subtracting $\lambda I_d$ changes nothing and
$4\norm x\norm y\le2$. This proves the upper bound.

For equality we need orthogonal unit vectors attaining the
optimal compressed norm. The next page proves the real rectangular
case directly, following the orthogonality argument of Bhatia
and \v{S}emrl~\cite{bhatia}.

\clearpage
\phantomsection\label{sec:shiftproof}
\pdfbookmark[2]{Why a scalar shift is necessary}{scalarshift}
\stephead{Proof of Theorem 5 continued. The scalar shift enforces equal norms}

Use orthonormal bases $V,W$ of the two spaces for a nonzero term. Write $A=V^\top MW$,
$B=V^\top W$, and choose $\lambda$ minimizing
$\|A-\lambda B\|_{\rm op}$. If $B\ne0$ the objective tends to
infinity at both ends. If $B=0$ choose zero. Zero value needs
no construction. Otherwise let $R=A-\lambda B$ with norm $s>0$.

For unit $v$ in the top right singular space of $R$, the derivative
of $\|(A-tB)v\|^2$ at $t=\lambda$ is $-2\ip{Rv}{Bv}$.
These derivatives bracket zero. Indeed, if they were all positive,
take unit maximizers at $\lambda-\epsilon$ as $\epsilon\downarrow0$.
A subsequence converges to a maximizer at $\lambda$ by compactness
and continuity. Along this subsequence the derivatives at $\lambda$
are bounded below by some $\delta>0$. Taylor expansion bounds the
new squared maximum by $s^2-\epsilon\delta+\epsilon^2\|B\|_{\rm op}^2$,
contradicting minimality. If all are negative use $\lambda+\epsilon$.
This quadratic form takes every intermediate value on that unit
sphere: in dimension one the two signs give the same value,
and in higher dimensions the sphere is connected. Hence choose
$v$ with $\ip{Rv}{Bv}=0$. The two unit vectors $VRv/s$ and $Wv$
are orthogonal and their bilinear score is $s$. Dividing them
by $\sqrt2$ produces $x,y$ as required. If a deletion loses no
rank the corresponding space is $\ker U^\top$, so choosing zero
shift proves the vanishing claim for supported $M$.\proofdone

\lead{Example. Why keeping the norm matters.}
Take two independent unit columns with absolute inner product
$\gamma\in(0,1)$, and $h=1$. Let $M$ project onto their full span.
If the ambient dimension is two, every unit target has score one.
The unshifted norm for the singleton split is $\gamma$, so it
would give a spurious positive width.

In dimension three the two spaces share the unused direction.
On that line the compressed difference has norm $|\lambda|$.
On the two remaining lines it has norm
$\gamma|1-\lambda|$: the lines are the respective perpendiculars
to the other column within the measured plane. Empty-side splits
contribute zero. Therefore
\[
 \mathcal D_1(M)=2\min_\lambda
    \max\{|\lambda|,\gamma|1-\lambda|\}
    =\frac{2\gamma}{1+\gamma}.
\]
Order two joins the columns and gives zero width for this score.
For $c=\gamma$ and $h=1$ the three-dimensional example also
attains the uniform loss bound of Theorem 1. The two ambient
dimensions have exactly the same column Gram matrix.

\lead{Sensitivity to small errors.}
In $\R^2$ take $u_1=e_1$, $u_2=\gamma e_1+\sqrt{1-\gamma^2}e_2$
and $M=e_1e_2^\top+e_2e_1^\top$, with $0\le\gamma<1$ and $h=2$.
At $\gamma=0$ the unit vectors $(e_1\pm e_2)/\sqrt2$ give scores
$\pm1$ and identical records. For $\gamma>0$ the two columns span
the plane and the mixed entry determines the missing product.
The diameter drops to zero. Yet the records of those same two
vectors differ by only $O(\gamma)$ entrywise. Exact identification
can be unstable.

\lead{Relation to earlier tests.}
At $h=1$ the support split is the complement-property argument of
Balan, Casazza and Edidin \cite[Theorem~2.8]{balan}.
Connectivity and magnitude measurements also occur in phase and
norm retrieval \cite{phasegraph,normretrieval}. Here we can
identify a particular score even when several target directions
remain possible. For $M=I_d$ the width is always zero.
For a general $M$ the extra step beyond testing injectivity is to
maximize its variation subject to the measured paths and the
equal-norm constraint simultaneously.

\clearpage
\section[Training policies]{How does training affect the comparison?}\label{sec:learnambiguity}
Fix a finite menu of policies $\pi$. Each includes a training
experiment and the action selected at each message. For task $i$ the desired vector is $\sigma_i q_i$, with a hidden
sign $\sigma_i\in\{-1,1\}$. At message $u$ let
$b_{i\pi}(u)=|\E_\pi[\sigma_i\mid u]|$. The real prediction may be any
vector in the selected span. With independent probability $\eta_i$
it is visible, and otherwise the prediction is zero. The policy's gain for task $i$ is
\[
 g_{i\pi}=q_i^\top M_{i\pi}q_i,\qquad
 M_{i\pi}=\sum_u\Pr_\pi(u)\,\eta_i b_{i\pi}(u)^2 P_{i,\pi(u)} .
\]
Each policy's message law and confidences are known independently
of the target directions. We compare only the listed policies.
They may select features, leaving the final coefficients free.

\lead{Why squared confidence?}
For a visible prediction $v$, put $m=\E_\pi[\sigma_i\mid u]$.
Its conditional squared loss is
$1-2m\ip{q_i}v+\norm v^2$. Completing the square in the chosen
subspace gives $v=mP_{i,\pi(u)}q_i$ and gain
$m^2\norm{P_{i,\pi(u)}q_i}^2$. Averaging proves the formula.
The result below uses only the displayed nonnegative mixture, so
it applies whenever that gain formula is valid.

\lead{What is being bounded?}
Each compatible instance has its own optimum. We bound the range
of those optima. A learner who only sees the record and must pick
one policy for all compatible targets faces a different problem.

\lead{Corollary 6 (exact conditional bounds).}
Use the same finite menu privately and jointly, including only
listed mixtures. Take worst loss after averaging over messages.
Each task supplies exact entries as in Theorem 4 for the pooled columns of
all actions. Enumerate every tuple of feasible sign vectors.
For independent targets there are at most
$\prod_i 2^{(k_i-\operatorname{rank} B_i-1)_+}$ tuples up to sign.
For a column subset $J$ its score is
$z_J^\top G_{JJ}^\dagger z_J$, by least squares. Compute every
policy gain at that same choice. For either a weighted mean or
worst loss, put $H$ equal to the weighted mean or minimum of gains,
respectively. For each tuple calculate
\[
 S=\max_\pi H((g_{i\pi})_i),\qquad
 P=H((\max_\pi g_{i\pi})_i),\qquad
 E^*=1-S,\qquad \Gamma=P-S .
\]
Taking extrema of these last two numbers gives their exact
conditional endpoints when targets are independently admissible.

\lead{Proof.}
Theorem 4 realizes every tuple, and all policy scores ignore the
unused directions. If there are known couplings between
targets, restore both global sign orientations per task before
testing joint feasibility. For semialgebraic couplings and algebraic
data, test the completing vectors as in Proposition A.1.\proofdone

\clearpage
\topic{Comparing policies}{When the private gain changes but the shared gain stays fixed}
\lead{A benchmark with two policies.}
Take the plane in three dimensions on page~\pageref{sec:shiftproof}
with $\gamma=1/3$. Task one has two possible projection gains,
$1$ and $1/2$, at the same first-order record. To see both, let
the columns have positive inner product. The normalized difference
of the columns has correlations $1/\sqrt3,-1/\sqrt3$. A unit
vector with correlations $1/\sqrt3,1/\sqrt3$ has squared projection
$1/2$. Its remaining energy lies perpendicular to the plane.
Task two is perfectly predictable when served.

A policy can serve either task, with zero prediction for the other.
Give both tasks weight $1/2$. With all signs known the best shared
gain is always $1/2$. The private gain is either $1$ or $3/4$.
Thus the same record admits costs $1/2$ and $1/4$. These are the
only possibilities by Theorem 4: up to global reversal the two
correlations can agree or disagree in sign.

Now let the first policy receive a fair sign through a channel
that flips it with probability $1/4$. Its posterior confidence is
$1/2$ for either message. Leave the second policy unchanged.
The first policy's task gain falls to $1/4$ or $1/8$.
The shared gain stays at $1/2$. The private gain becomes $5/8$
or $9/16$, so the two costs are $1/8$ and $1/16$.
The difference between them has shrunk by a factor of four.

\lead{An upper bound across all records, for means only.}
Write $\omega_i$ for the weights. Let
$\nu=(\nu_i)_i$ be a tuple of private policies. Then the diameter
of the sharing cost across indistinguishable instances is at most
\[
 \max_{\nu,\pi}\sum_i\omega_i
             \mathcal D_{i,h}(M_{i\nu_i}-M_{i\pi}),
\]
using the dictionary of each task. \par\lead{Proof of the contrast bound.} To bound $\Gamma(q)-\Gamma(q')$
take a private maximizer for $q$ and a shared maximizer for $q'$.
Write $F_\nu$ for the weighted private gain at this tuple of
policies and $F_\pi$ for the weighted shared gain. Then
\[
 \Gamma(q)-\Gamma(q')
 \le [F_\nu(q)-F_\pi(q)]-[F_\nu(q')-F_\pi(q')] .
\]
Indeed $F_\pi(q)$ is at most the shared optimum at $q$, and
$F_\nu(q')$ is at most the private optimum at $q'$. Apply Theorem 5
task by task and interchange instances for the other sign.\proofdone

A quadratic term common to all policies cancels even when its
own ambiguity is large.

\clearpage
\topic{Summed interactions}{What survives if only the moments are known?}\label{sec:trainedmoment}
The detailed record in Theorem 4 can be large. Suppose instead that only
the sums $m_{ik}(a)$ of Theorem 1 are observed. Keep the policy law of
Corollary 6 fixed across compatible instances. We can still bound both
optima after training.

\lead{Corollary 7 (sharp loss of information after training).}
Assume the spectral interval of Theorem 1 with its $D$. For either
aggregate take any two compatible instances with private gains
$P,P'$ and shared gains $S,S'$. Then
\[
 |E^*-E^{*\prime}|\le D\max(S,S'),\qquad
 |\Gamma-\Gamma'|\le (2D-D^2)\max(P,P').
\]
In particular, with
$\kappa_i=\sup_\pi\sum_u\Pr_\pi(u)\eta_i b_{i\pi}(u)^2$
one may replace the two maxima by $H((\kappa_i)_i)$.
The first coefficient needs only one task. Both are sharp for the worst task with at least two tasks. For the mean,
also use $\Gamma\le\sum_i\omega_i\kappa_i-
\max_i\omega_i\kappa_i$ when the same policies are available
privately and jointly.

\lead{Proof.}
Equation~\eqref{eq:gainratio} gives $g'\ge(1-D)g$ and $g\ge(1-D)g'$ for any one
projection gain at compatible targets. Nonnegative combinations
with the same coefficients preserve these inequalities. So do
$H$ and the policy maxima. This proves the first claim. For
$\Gamma'\ge\Gamma$,
\[
 \Gamma'-\Gamma
 \le P'-P+DS\le P'-(1-D)P\le(2D-D^2)P'.
\]
Swap the roles for the opposite sign. Here $S\le P$ and $P\ge(1-D)P'$. For the weighted cap, a
shared policy can secure the largest single weighted private gain.
The function $\sum_i x_i-\max_i x_i$ is nondecreasing in every
coordinate. Apply it to $x_i=\omega_i\max_\pi g_{i\pi}$.
The one-action and two-path witnesses of Theorem 1 attain the two
coefficients separately at full confidence. Multiplying all gains
by a fixed $\eta\in(0,1]$ preserves equality. For instance, reveal
the input independently with probability $\eta$ and require zero
prediction otherwise.\proofdone

\lead{Computation.}
Evaluate every policy twice, replacing each projection loss by
the two endpoints on page~\pageref{sec:interupper}. This brackets
the two optima. Subtract using opposite endpoints as in the proof of Theorem 1. For sharper bounds
apply Corollary 6 whenever the detailed record is available. All three
methods keep the architectural constraints separate from what
the training messages reveal.

\lead{Using the actual spectrum.}
For one known $L$ take its distinct eigenvalues $\lambda_j$,
including zero only when present. Sharpen the bounds on the gain
by minimizing and maximizing $\sum_{\lambda_j>0}x_j$ subject to
\[
 x_j\ge0,\qquad \sum_j x_j=1,\qquad
 \sum_j \lambda_j^k x_j=m_k\quad(1\le k\le h).
\]
These endpoints are exact for this action alone. Take $x_j$ to be
the target energy in eigenspace $j$. Conversely choose one unit
vector per eigenspace and sum them with coefficients $\sqrt{x_j}$.
With $r$ distinct positive eigenvalues, $h\ge r$ suffices by
interpolating the positive-spectrum indicator at zero and these
$r$ points. Separate action bounds can miss common-target
constraints. For algebraic data impose all moment equations on
one unit vector per task and use Proposition A.1 for arbitrary accuracy.

\clearpage
\section[Finite training]{Can short measurements predict a long training run?}\label{sec:steps}
After one gradient step, knowing every single-feature fit can
still leave the squared error uncertain by $1/4$. With two tasks,
the uncertainty in the penalty for sharing can reach $0.47247$.
The distinction comes from fitting the same observations to two
different questions. The loss compares two targets. The penalty
compares two decisions on each of those targets.

\lead{Experiment.}
Keep the finite menu and the unit targets of Section 1. In place of
an exact refit, take $T\ge1$ full gradient steps from zero on
$\tfrac12\norm{A\theta-q}^2$ with known step $\eta>0$.
Write $L=\eta AA^\top$, $0\preceq L\preceq I$. Each choice can
have its own known scale. No lower bound on the positive spectrum
is imposed. The reported loss is the squared residual without the half.
Subtracting successive predictions gives
\[
 r_{t+1}=(I-L)r_t,\quad r_0=q,\qquad
 R_T=q^\top f_T(L)q,\quad f_T(x)=(1-x)^{2T}.
\]
Richt\'arik's iteration question \cite{richtarik} motivates fixing
the horizon even for exactly solvable systems. We use only the
elementary residual identity. The operators stay fixed during
training. The observer knows the columns and sees every individual
interaction through order $h\ge1$, even across choices, and every
small exact refit of Proposition 3. The target correlations themselves
remain hidden. We allow any finite ambient dimension.

\lead{The scalar problem.}
For a continuous score $f$ on $[0,1]$, let $C_h(f)$ consist of
\[
 \left(\int f\,d\mu,\int f\,d\nu\right),\qquad
 \int x^j\,d\mu=\int x^j\,d\nu\quad (0\le j\le h)
\]
for probability laws on that interval. This convex, compact set
is symmetric across the diagonal. Each law can be replaced by at
most $h+2$ atoms by applying Carath\'eodory to $(x,\ldots,x^h,f(x))$.
The spectral law of $L$ at $q$ puts mass $\norm{P_\lambda q}^2$
at each eigenvalue $\lambda$, with $P_\lambda$ its eigenprojection.
Summing equal interaction entries gives equal moments. Why should
this much weaker scalar test suffice for a worst case with every
entry observed?

\begin{center}
\begin{tikzpicture}[x=3.3cm,y=3.3cm,>=Stealth,font=\footnotesize]
\foreach \x/\caption in {0/{One loss},5.7/{Cost of sharing}}{
\begin{scope}[xshift=\x cm]
\fill[wash] (0,0) plot[domain=0:1,samples=60] (\x,\x*\x)
 plot[domain=1:0,samples=60] (\x*\x,\x) --cycle;
\draw[sea] plot[domain=0:1,samples=60] (\x,\x*\x);
\draw[sea] plot[domain=0:1,samples=60] (\x*\x,\x);
\draw[dashed,slate] (0,0)--(1,1);
\draw[slate,->] (0,0)--(1.08,0) node[right] {$x$};
\draw[slate,->] (0,0)--(0,1.08) node[above] {$y$};
\node[ink] at (.54,-.14){\caption};
\end{scope}}
\draw[rust,<->,thick] (.25,.25)--(.25,.5) node[midway,right] {$D$};
\begin{scope}[xshift=5.7cm]
\draw[rust,<->,thick] (.39685,.15749)--(.39685,.62996) node[midway,right] {$H$};
\end{scope}
\end{tikzpicture}\par
\end{center}
\captionline{One step and one moment}{The shaded set contains the
loss pairs allowed in two worlds. The greatest vertical distance
from the diagonal measures one loss. The longest full vertical
chord measures sharing. Both constructions use the same features
in the two worlds.}

\clearpage
\topic{Simultaneous realization}{Hiding one sign from every short experiment}\label{sec:twotargets}
\lead{Theorem 8 (two targets for a whole table).}
Choose a finite list of continuous scores $f_j$ and any pair
$(a_j,b_j)\in C_h(f_j)$ for each. There exist known matrices $A_j$
with $L_j=A_jA_j^\top\preceq I$ and just two orthogonal unit
targets $q_+,q_-$ such that
\[
 (q_+^\top f_j(L_j)q_+,q_-^\top f_j(L_j)q_-)=(a_j,b_j)
 \quad\text{for every }j .
\]
The full pooled record agrees, including mixed products and small
refits. Thus scalar membership is also sufficient over designs.
The matrices may differ between choices, but are identical in
both worlds. A prescribed dictionary can be more informative.

\lead{Proof.}
First work separately for each pair. Take a diagonal matrix $L$
listing the atoms of its two laws on disjoint coordinate blocks.
Put their square-root masses in orthogonal unit vectors $p_+,p_-$
on the respective blocks. With $e=(p_++p_-)/\sqrt2$ and
$z=(p_+-p_-)/\sqrt2$, moment matching gives
$e^\top L^jz=0$ for $0\le j\le h$.
Start with $B=\sqrt L$, $G=B^\top B$, $a=B^\top e$, $b=B^\top z$.
Then $b\perp K_h$ where
$K_i=\operatorname{span}\{a,Ga,\ldots,G^{i-1}a\}$.

Rotate the columns of $B$ into an orthonormal basis adapted to
$K_1\subseteq\cdots\subseteq K_h$, completed arbitrarily.
This preserves $BB^\top$. Within the resulting column Gram graph
an $e$-correlation cannot reach a $z$-correlation in fewer than
$h$ edges. Indeed, the former starts in $K_1$ and every edge
advances at most one level since $GK_i\subseteq K_{i+1}$.
This also covers a stopped chain or $a=0$.

Identify the two directions $e,z$ across choices and keep all their
orthogonal complements private. Put $q_\pm=(e\pm z)/\sqrt2$.
Cross-choice Gram edges can only join two columns touching the
same endpoint. Thus a walk between unlike endpoints still needs
at least $h$ edges inside some choice. A word of at most $h$
columns has at most $h-1$ edges, so a nonzero product either uses
the sign twice or never. In a refit on at most $h$ columns, each
connected component has correlations unchanged up to a common sign.
Its projection energy is unchanged. The scores follow by the
isometries used in the construction.\proofdone

\clearpage
\topic{Measurement order}{The sharp error after a fixed number of steps}\label{sec:steporder}
\lead{Theorem 9 (loss and measurement order).}
Let $D_h(f)=2\min_{\deg p\le h}\norm{f-p}_{\infty,[0,1]}$.
For $f=f_T$, the sharp diameter of the optimal trained loss
$E_T^*$ is $D_h(f_T)$, for either aggregate of Section 1.
It vanishes exactly for $h\ge2T$. Otherwise
\[
 D_h(f_T)\le\min\{1,4\exp(-h^2/(4T))\},\qquad
 D_h(f_T)\le1/4\ \Longrightarrow\ h^2\ge T/3 .
\]
In particular any fixed diameter tolerance in $(0,1/4]$ requires
and suffices with order $\Theta(\sqrt T)$ in the worst case.

\lead{Proof.}
Matching moments cancel any $p$ of degree at most $h$. The maximum
difference of expectations is exactly $D_h(f)$ by classical
approximation duality \cite{wu}. To see equality, if the error is
positive take $h+2$ alternating extrema $x_i$ of a best residual.
The weights $1/\prod_{j\ne i}(x_i-x_j)$ annihilate all such $p$
by Lagrange interpolation of the leading coefficient. Their signs
alternate. Normalize the positive and negative parts separately
to probabilities. Their residual averages differ by twice the
uniform error. Theorem 8 realizes both with all entries matched.
One choice repeated for every task gives equality. Minima, maxima
and weighted averages cannot enlarge the uniform bound.

For clarity we give the classical monomial estimates
\cite{sachdeva}. At $y=1-x=\cos\theta$, $y^{2T}$ is
$\E\cos(S\theta)$ for a sum $S$ of $2T$ independent fair signs.
Keeping $|S|\le h$ gives a polynomial of degree at most $h$.
The omitted mass is at most $2\exp(-h^2/(4T))$ by the exponential
moment bound $\cosh t\le\exp(t^2/2)$. Conversely a polynomial
within $1/8$ of $f_T$ drops by at least $1-e^{-1}-1/4$
between $0$ and $1/(2T)$. Markov's derivative inequality on $[0,1]$
bounds its slope by $2h^2(9/8)$. Comparing the two gives
$h^2\ge(3/4-e^{-1})8T/9>T/3$.
Exact determination follows from the degree.\proofdone

The order counts interactions, not the number of entries or
the running time to collect them. With individual measurements
and a given design, Theorem 5 can exploit further structure.

\clearpage
\topic{The cost of sharing}{A vertical slice measures the uncertainty in sharing}\label{sec:stepcost}
\lead{Theorem 10 (sharp worst-task sharing diameter).}
For at least two tasks put $C=C_h(f_T)$ and let $[l(t),u(t)]$
be its vertical slice at $t\in[0,1]$. Use the same $T$ and menu
for shared and private training. The largest possible difference
in $\Gamma_T=E_T^*-I_T^*$ is
\[
 \boxed{H=\max_{0\le t\le1}(u(t)-l(t))
 =\min_{0\le s\le1}\left[
 \max_{(x,y)\in C}(y-sx)-\min_{(x,y)\in C}(y-sx)\right].}
\]
In particular $D_h(f_T)\le H\le\min(1,2D_h(f_T))$.
The same square-root order is necessary and sufficient for a
fixed small tolerance.

\lead{Proof.}
The longest vertical chord is the largest $y$ with $(0,y)\in C-C$.
The concave upper boundary of $C-C$ has a supporting line there
since its horizontal projection is $[-1,1]$. This proves the
second formula with unrestricted slope. Negative slopes give width
at least one by the diagonal. For $s>1$, symmetry gives width
$s$ times the width at $1/s$. Thus $[0,1]$ suffices.

Let the extremes of $y-sx$ be $m_s,M_s$. Every entry in world two
lies between $s$ times its world-one entry plus $m_s$ and the same
quantity with $M_s$. Both shared and private optima preserve these
inequalities, since $s\ge0$. Hence
$\Gamma_2\le s\Gamma_1+M_s-m_s$ where subscripts denote worlds.
Use $\Gamma_1\ge0$, $s\le1$ and interchange the worlds for the upper bound.

Take a maximizing $t$. One common action has pair $(t,u(t))$ on
every task. Each task has a dedicated action with pair $(t,l(t))$
there and $(1,1)$ elsewhere. By Theorem 8 these choices coexist
with a single pair of targets, even if the same target is used
on every task. Their sharing costs are $0$ and $H$. The diagonal
and the slope $s=1$ give the two comparisons with $D_h$.\proofdone

\lead{One step, one moment.}
For $y=1-x$ with mean $m$, the second moment ranges from $m^2$
to $m$. Hence $D_1=1/4$, $l(t)=t^2$, $u(t)=\sqrt t$ and
$H=3/4^{4/3}$ at $t=4^{-2/3}$. More generally, writing $n=2T$, the same fixed-mean
argument gives $l(t)=t^n$ and $u(t)=t^{1/n}$ at order one.
Indeed, a mean $m$ allows all moments in $[m^n,m]$ by mixing
a point mass with the Bernoulli law of that mean.
The exact-refit expression
$2D_1-D_1^2=7/16$ would underestimate the one-step uncertainty.

\clearpage
\topic{Computation}{Bounds one can actually evaluate}\label{sec:stepcompute}
\lead{Corollary 11 (finite programs).}
For rational weights and a fixed number of tasks the sharp
diameters for either aggregate are computable to arbitrary
absolute accuracy over all finite menus. For worst-task loss and
sharing, two linear programs on a finite grid give lower bounds
and explicit upper bounds converging to the sharp answers.

\lead{Proof.}
For a general aggregate from Section 1, keep the winning common
choice and a best choice for each individual task in both worlds.
At most $2(s+1)$ actions remain for $s$ tasks, with neither
optimum changed. Optimize the difference of the two sharing costs
over tables with each pair in $C$. Theorem 8 makes this exact.
Use the atomic description before Theorem 8 and polynomial
inequalities for minima and maxima. Proposition A.1's real
quantifier elimination argument applies. This calculation can
be expensive.

For the grid programs let $n=2T$ and use $x_i=i/N$, $N\ge n$.
Form $C_N$ by using only these atoms in $C$. Maximize $y-x$
over $C_N$ for the loss, and $y-y'$ for two pairs in $C_N$
with common first coordinate for the sharing cost. Both use
only linear constraints on the weights. Denote the answers by
$d_N,H_N$. They are lower bounds because the grid is admissible.

For any continuous-domain witness, replace an atom $x$ by
$Z/N$ with $Z$ binomial with parameters $N,x$. Every moment
through degree $h$ remains matched since the new $j$th moment
is a polynomial of degree at most $j$ in $x$. Taylor's theorem
bounds the displacement of each score by
$\delta=n(n-1)/(8N)$, using variance at most $1/(4N)$.
Consequently $D_h(f_T)\le d_N+2\delta$. For sharing, take the
minimizing slope for $C_N$ in Theorem 10. The diagonal segment is
still present by mixing the endpoints. At this slope the two
extrema move by at most $2\delta$ each, so $H\le H_N+4\delta$.
This avoids requiring two rounded first coordinates to coincide.
All four bounds concern exact program values.\proofdone

\lead{Two targets or many decisions?}
Sparse matrix functions obey graph distance bounds \cite{benzi}.
Theorem 8 uses separation to hide two targets for arbitrary
continuous scores. For training losses, T6, Theorems 55--56,
uses a larger construction to hide every selection of endpoints
on one record. This is what makes its decision bound sharp.

\clearpage
\appendix
\section[Finite computation]{A finite certificate without a spectral gap}\label{sec:outputbudget}
\lead{Proposition A.1 (general finite contraction networks).}
Let a common action specify finitely many real tensor contractions
with a fixed finite list of graph choices, allowing cycles and
shared parameters. Assume the parameters and all budget tests
have a semialgebraic description over real algebraic data.
Assume the private problems have the same description with separate actions. For unit algebraic targets, polynomial outputs and a maximum or
an algebraically weighted mean of squared losses, there is a
finite algorithm returning intervals of arbitrarily small positive
rational width for $E^*$ and $\Gamma$. Assume feasibility and
zero prediction available for all tasks together. In particular,
no independence or lower singular value assumption is needed.

\lead{Proof.}
Keep all coupled parameters in the same existential formula.
Each tensor entry is a finite sum of products, even when a variable
occurs at multiple vertices. At a rational threshold $u$ ask
whether there is a feasible choice with aggregate loss $<u$.
This is a question over the real closed field \cite{basu}.
Quantifier elimination decides it. It tests $E^*<u$ even if
the optimum is not attained, a relevant distinction for tensor
networks \cite{tnstates}. Bisect $[0,1]$. Repeat for each private
problem. Each aggregate is $1$-Lipschitz in sup norm, so intervals
of width $\epsilon/2$ suffice for a final width $\epsilon$ by
the endpoint subtraction on page~\pageref{sec:interupper}.\proofdone

\lead{Eliminating free coefficients first.}
For arbitrary column overlap, select independent columns $A_J$
spanning the output space, with Gram matrix $G_J$.
Then its residual is
\[
 R=\frac{\det([A_J,q]^\top[A_J,q])}{\det G_J}.
\]
The Schur complement gives this formula. Independence requires
$\det G_J>0$. Spanning requires that adjoining any column gives
zero Gram determinant. The empty determinant is one. Branching
over $J$ gives polynomial tests even at rank changes, using only
contractions of pairs of outputs. Keeping the coefficients
instead is often simpler.

\lead{When only inner and outer menus are known.}
For example, prices with fixed rational powers of nonnegative quantities admit polynomial tests by introducing roots. For a partially known budget
let $\mathcal A_-$ contain certified feasible actions and
$\mathcal A_+$ an outer menu covering every feasible action.
Assume $\mathcal A_-$ is nonempty. Then
\[
 E_+\le E^*\le E_-,\qquad
 (E_+-I_-)_+\le\Gamma\le E_--I_+ ,
\]
where subscripts specify the action set. These follow by inclusion.
Use certified sets with semialgebraic tests for the bisection
algorithm. The intervals need not shrink unless the budget tests improve.
General spectral-point evaluation and efficient global optimization
are separate open issues here.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\label{sec:refs}
\markboth{References}{References}
\begingroup
\makeatletter
\renewcommand\section{\@ifstar{\@gobble}{\@gobble}}
\makeatother

\endgroup

\end{document}